\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newcommand{\Zp}{\mathbb Z_p}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\newcommand{\leg}[1]{\left(\frac{#1}{p}\right)}
\newcommand{\Fp}{\mathbb F_p}
\allowdisplaybreaks[1]
\newtheorem{introcorollary}[introtheorem]{Corollary}
\newcommand{\OO}{\mathcal O}

\title[Conjugate tangents and binomial moments]{Conjugate tangents at the equianharmonic point and binomial moments at discriminants $-3$ and $-27$}
\date{December 28, 2026}
\hypersetup{pdftitle={Conjugate tangents at the equianharmonic point and binomial moments at discriminants -3 and -27},pdfauthor={Santiago Pineda Montoya and Vedran Mendusic}}
\begin{document}
\begin{abstract}
We give proposed proofs of polynomial and reciprocal moment congruences
of Zhi-Hong Sun at the bases $-192$ and $-12288000$. For primes inert
in the Eisenstein field, a comparison over the modular invariant zero
has three distinct tangents. The two conjugate tangents determine both
coefficients of a local Frobenius correction. Transferring these coefficients
to a rational point gives the second digit of a sextic quadratic moment
and of three reciprocal moments. At split primes we specialize a
modular polynomial and its derivative, combining them with results
of Beukers, Sun and Ye. A related comparison of unweighted sums loses
one digit at $23$, where we give an explicit counterexample and a
denominator-free congruence.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
The two bases in this paper occur on one Fricke quotient. They have
very different arithmetic descriptions. The cubic base comes from
an elliptic curve with an automorphism of order three. The sextic base
comes from a quotient by a subgroup of order three. We exploit the
extra automorphisms by comparing the first two derivatives of
truncated periods along distinct branches through the same point.

We use the numbering of Z.-H.~Sun's conjectures on polynomial moments
\cite[Conjectures 2.1--2.2]{poly} and on reciprocal moments
\cite[Conjectures 5.1--5.2]{aims}. The earlier version
\cite[Conjectures 2.1--2.2]{early} uses lower precision and a
different prime range. We also examine \cite[Conjecture 4.21]{deb}.

\subsection{Notation and main results}
Let $p>3$ be prime. For $d=3,4,6$ put
\[
\begin{array}{c|c|r|r}
d&g_{d,k}&b_d&N_d\\ \hline
3&\binom{2k}k^2\binom{3k}k&-192&108\\
4&\binom{2k}k^2\binom{4k}{2k}&-144&256\\
6&\binom{2k}k\binom{3k}k\binom{6k}{3k}&-12288000&1728
\end{array}
\]
For $d=6$ require $p>5$. With $\chi=\leg{10}$ the Legendre symbol,
put $\epsilon_3=\epsilon_4=1$ and $\epsilon_6=\chi$. Define the signed
moments by
\[
 (S_d,K_d,M_d,J_d,C_d,D_d,T_d)
 =\epsilon_d\sum_{k=0}^{p-1}\frac{g_{d,k}}{b_d^k}
 \left(1,k,k^2,k^3,\frac1{k+1},\frac1{(k+1)^2},\frac1{2k-1}\right).
\]
The fractions are evaluated before reduction. For $k=p-1$ the
binomial product has valuation three, and for $k=(p+1)/2$ its central
factor is divisible by $p$. Thus these moments belong to $\Zp$.

Call $p$ split if $p\equiv1\bmod3$ and inert if $p\equiv2\bmod3$.
For a split prime use the representation $4p=x^2+27y^2$ and set
$X=x^2$, $Z=p^2/X$. For existence, factor $p$ in the Euclidean ring
$\mathbb Z[(1+\sqrt{-3})/2]$. A generator of norm $p$ can be chosen
congruent to $1$ modulo $3$ since the six units map bijectively to the
six units of the quotient ring. Its coefficient of $\sqrt{-3}/2$ is
then divisible by three. The choice up to conjugation gives the same
$X$, and $p\nmid X$ by the norm equation. At an inert prime write
\[
 B=\binom{\lfloor2p/3\rfloor}{\lfloor p/3\rfloor},\qquad
 L=(2p+1)B^2 .
\]

\begin{introtheorem}[Polynomial moments]\label{thm:poly}
For split primes the following congruences hold modulo $p^3$.
\[
 \begin{aligned}
 M_3&\equiv 2X/125-27p/250+11Z/250,\\
 J_3&\equiv 21X/6250-221p/12500-447Z/12500,\\
 M_6&\equiv (121213X/2-242919p+493Z)/32388554 .
 \end{aligned}
\]
For inert primes $p>5$ the following congruences hold modulo $p^2$,
with $p\notin\{11,23\}$ required only in the last line.
\[
 \begin{aligned}
 M_3&\equiv 2L/25+19p/250,\\
 J_3&\equiv -27L/625+137p/12500,\\
 M_6&\equiv 800L/64009+60853p/16194277 .
 \end{aligned}
\]
\end{introtheorem}

\begin{introtheorem}[Reciprocal moments]\label{thm:recip}
For $p>3$ in the cubic rows and $p>5$ in the sextic rows,
the middle column is taken modulo $p^3$ for $C_d,T_d$ and modulo
$p^2$ for $D_d$. The last column is taken modulo $p^2$ throughout.
\[
\begin{array}{c|c|c}
 &\text{split}&\text{inert}\\ \hline
 C_3&3X/2-4p-p^2&2L+p\\
 D_3&X/4-3p&13L+p/2\\
 T_3&-3X/4+9p/8+3Z/8&-L/2+3p/8\\[2pt]
 C_6&-26082y^2/5+2p-\chi p^2&1280L+1922p/5\\
 D_6&(-112604X+293656p)/25-\chi p&11776L-(68448/25+\chi)p\\
 T_6&-177X/200+53199p/32000+56157Z/64000&
      -L/20+3441p/32000
\end{array}
\]
\end{introtheorem}
The split columns are proved in Section~\ref{sec:split} and the inert
columns in Sections~\ref{sec:input}--\ref{sec:finish}.
The following result records the unweighted consequence and the
precision of its comparison.

\begin{introcorollary}[The exceptional prime]\label{thm:exception}
For $p>5$ split, $S_3\equiv S_6\equiv X-2p-Z\pmod{p^3}$.
For $p>5$ inert put
$U=\binom{\lfloor2p/3\rfloor}{\lfloor p/12\rfloor}$, and let
$c=1$ for $p\equiv5\bmod12$, $c=7$ for $p\equiv11\bmod12$. Then
\[
 S_3\equiv\frac{3p^2}{4B^2}\equiv\frac{3p^2}{c^2 U^2},
 \qquad S_6\equiv\frac{483p^2}{3200B^2}\pmod{p^3}.
\]
Thus $161S_3\equiv800 S_6\pmod{p^3}$ at every such inert prime.
The congruence $S_3\equiv(800/161)S_6\pmod{p^3}$ fails precisely
at $p=23$ in this range.
\end{introcorollary}
See Section~\ref{sec:exception} for the proof.

\subsection{Earlier results}
Sun \cite[Theorems 2.8, 3.7, 4.7, 5.8]{forms} obtained the cubic
moments modulo $p^2$, including the inert evaluations. His upper
cutoff for the two weights in $k+1$ is $p-2$. We retain the endpoint
explicitly. Sun and Ye \cite[Theorem 1.17]{sy} supply the split sextic
period. The split affine and first reciprocal sextic evaluations are
Sun's \cite[Theorem 5.1]{prod}. His product formula
\cite[Theorem 2.1]{prod} and the moment reductions there already
give the split sextic polynomial evaluation in combination with
\cite{sy}. We give the deductions to identify exactly where the
new comparison enters.

Our modular inputs come from Beukers \cite{beu}. Related affine
weights occur in our preprints on truncations \cite[Theorem 28.1]{earlier}
and on dilation \cite[Corollary D]{dilation}. The former explicitly
assumes transfer and crystalline comparison results. We use neither
of these preprints as a proof input. An earlier comparison of two
coefficients in an odd coordinate appears in our work on reciprocal
weights \cite[Section 4.1]{paired}. Here the rational base coordinate
has no prescribed odd symmetry. We determine a constant Laurent
coefficient by the two conjugate tangents over $j=0$.
We make no claim of priority for the previously known evaluations or
for consequences of existing formulas.

\section{Proof strategy and dependencies}
The finite shifts relate the tables to three numbers per base.
At ordinary primes we can divide by $S_d$. At inert primes we
use a Laurent series attached to the cubic coordinate, first at the
quartic point and then at the sextic point.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 every node/.style={font=\small,align=center,inner sep=4pt},
 i/.style={draw,rounded corners=2pt},
 e/.style={i,dashed,draw=citeblue},
 f/.style={i,thick,fill=black!6}]
\node[e] (sun) at (-4.65,0) {Sun \cite{forms,prod}\\Sun and Ye \cite{sy}};
\node[e] (beu) at (0,0) {Beukers \cite{beu}};
\node[i] (sh) at (4.6,0) {Finite shifts\\Lemma~\ref{lem:shift}};
\node[i] (sp) at (-4.65,-1.6) {Ordinary branch\\Lemma~\ref{lem:split}};
\node[i] (md) at (0,-1.6) {Modular data\\Lemma~\ref{lem:charts}};
\node[i] (in) at (4.6,-1.6) {Inert input\\Section~\ref{sec:input}};
\node[i] (tran) at (0,-3.1) {Laurent transfer\\Lemma~\ref{lem:transfer}};
\node[i] (tang) at (0,-4.65) {Conjugate tangents\\Lemma~\ref{lem:tang}};
\node[i] (ord) at (-4.65,-6.15) {Split tables\\Section~\ref{sec:split}};
\node[i] (ss) at (4.6,-6.15) {Inert tables\\Section~\ref{sec:finish}};
\node[f] (ab) at (0,-7.6) {Theorems~\ref{thm:poly}, \ref{thm:recip}};
\node[f] (c) at (0,-8.8) {Corollary~\ref{thm:exception}, Section~\ref{sec:exception}};
\draw[->] (sun)--(sp);\draw[->] (beu)--(md);\draw[->] (md)--(sp);
\draw[->] (sp)--(ord);\draw[->] (sh)--(in);
\draw[->] (sun.north) -- ++(0,.45) -| (3,-.9) -| (in.north west);
\draw[->] (md)--(tran);\draw[->] (in)--(tran);\draw[->] (tran)--(tang);
\draw[->] (tang)--(ss);\draw[->] (in)--(ss);
\draw[->] (ord)--(ab);\draw[->] (ss)--(ab);\draw[->] (ab)--(c);
\end{tikzpicture}
\end{center}
Dashed boxes indicate external inputs. The finite shifts and Sun's
product formula in Lemma~\ref{lem:shift} are used in both tables and
in Corollary~\ref{thm:exception}. All computations at isolated primes
are specified below.

\section{Finite shifts and the product formula}\label{sec:shifts}
We suppress $d$ and write $z=N_d/b_d$, $s=(d-1)/d^2$,
$A=(z-1)/(zs)$ and $h_k=g_{d,k}/b_d^k$.
A minus superscript on a sum omits $k=p-1$.
\begin{lemma}\label{lem:shift}
For $p>d$, with $p>5$ when $d=6$, the following identities hold
modulo $p^3$, except for the last line which holds modulo $p^2$.
\begin{align}
 C^-&\equiv C+\epsilon_d p^2,\qquad
 SC^-\equiv S^2+A K^2+p^2,\label{e:prod}\\
 C^-&\equiv 2S+K/s+2A M,\label{e:m}\\
 (1-z)J&\equiv z(3M/2+(s+1/2)K+sS/2),\label{e:j}\\
 T&\equiv 2zs C^-+2(z-1)K-S,\label{e:t}\\
 D&\equiv (2+1/s)C^-+2AK-S/s-\epsilon_dp.\label{e:d}
\end{align}
\end{lemma}
\begin{proof}
The ratio of consecutive terms gives
$(k+1)^3h_{k+1}=z(k+1/2)(k^2+k+s)h_k$.
Lucas' congruence gives $h_p\equiv h_1=zs/2\bmod p$.
At $k=p-1$ the multiplier on the right is $-zs/2$ modulo $p$,
a unit. Thus $h_{p-1}\equiv-p^3\bmod p^4$, giving the first
endpoint correction. In Sun's theorem \cite[Theorem 2.1]{prod}
take $a=-1/d$, $m=4/z$. The summand
$\binom{2k}k\binom ak\binom{-1-a}k/m^k$ equals $h_k$
by the same ratio. If $v$ is the least residue of $a$, then
$a'=(a-v)/p=-j/d$ where $1\le j=(1+dv)/p<d$ and $jp\equiv1\bmod d$.
Hence $j=1$ or $d-1$, so $a'(a'+1)=a(a+1)=-s$.
The coefficient $(m-4)/(4a(a+1))$ is $A$ and the endpoint
is $p^2$. Both sides are unchanged by squaring the sign
$\epsilon_d$. This proves \eqref{e:prod}.

For the shifts, sum the differences of $k^\ell h_k$ from $0$ to $p-1$
and multiply by $\epsilon_d$. With $\ell=3$ this gives
\eqref{e:j} since the endpoint is $\epsilon_dp^3 h_p$.
For $\ell=2$ the polynomial division
\[
 \frac{(k+1/2)(k^2+k+s)}{k+1}=k^2+k/2+s-s/(2(k+1))
\]
gives $\epsilon_d p^2h_p=(z-1)M+zK/2+zsS-zsC/2$.
Replacing $C$ by $C^--\epsilon_dp^2$ proves \eqref{e:m}.
With $\ell=1$ the quotient after dividing again is
$k-1/2+(s+1/2)/(k+1)-s/(2(k+1)^2)$.
The endpoint $\epsilon_dp h_p$ now supplies $-\epsilon_dp$
in \eqref{e:d}. Finally,
\[
 \frac{4(k+1)^2h_{k+1}}{2k+1}=2z\left(k+\frac{s}{k+1}\right)h_k,
 \qquad \frac{4k^2}{2k-1}=2k+1+\frac1{2k-1}.
\]
Subtracting and summing gives
$2zs C+2(z-1)K-S-T=4\epsilon_dp^2h_p/(2p-1)$.
The right side is $-2\epsilon_dp^2zs$ modulo $p^3$, giving
\eqref{e:t}.
\end{proof}

\section{Modular parameters and periods}\label{sec:charts}
Write $F_d(t)=\sum_{k\ge0}g_{d,k}t^k$ and let $P_d(t)$ denote its
truncation to $k<p$, without a sign. For $\tau$ in the upper
half-plane write $q=e^{2\pi i\tau}$, $\partial=q\,d/dq$ and
$\eta_m=\eta(m\tau)$, with $\eta(\tau)=q^{1/24}\prod_{n\ge1}(1-q^n)$.
Put $h=(\eta_3/\eta_1)^{12}$, $H=(\eta_2/\eta_1)^{24}$
and let $j=q^{-1}+744+\cdots$ be the classical modular invariant.

\begin{lemma}\label{lem:charts}
The mirror parameters and the squares of the associated multipliers
are
\[
 t_3=\frac{h}{(1+27h)^2},\quad
 t_4=\frac{H}{(1+64H)^2},\quad t_6=\frac1j,\qquad
 a_3=\frac{1+243h}{1+27h},\quad a_4=\frac{1+256H}{1+64H}.
\]
With $\Theta_d=F_d(t_d)$, one has
\begin{align}
 j&=\frac{(1+27h)(1+243h)^3}{h}=\frac{(1+256H)^3}{H},
 \label{e:jfun}\\
 \Theta_6^2&=a_3\Theta_3^2=a_4\Theta_4^2,\qquad
 \Theta_3=\partial\log h,\label{e:period}\\
 \frac{\Theta_d(q)}{\Theta_d(q^p)}&\equiv P_d(t_d(q))\pmod{p^3}
 \qquad(p>5).\label{e:beu}
\end{align}
\end{lemma}
\begin{proof}
We use Beukers \cite[Appendices A and C, Sections 9.2--9.4]{beu}.
The two parameters $h,H$ are Hauptmoduln on $X_0(3),X_0(2)$.
The poles of $j$ are at their two cusps, of orders $1,3$ and
$1,2$ respectively, by the cusp widths. Substituting the eta
products in the two right sides of \eqref{e:jfun} gives
\[
 q^{-1}+744+196884q+21493760q^2+864299970q^3+O(q^4).
\]
Indeed one may use
$h=q\prod_{n\ge1}(1+q^n+q^{2n})^{12}$ and
$H=q\prod_{n\ge1}(1+q^n)^{24}$ through degree five.
Each difference from $j$ is a polynomial in $h$ or $H$ of degree
at most three or two, vanishing to order four at zero. This proves
\eqref{e:jfun}.

The modular identities in the same appendix give
$t_3\Theta_3^3=(\eta_1\eta_3)^6$,
$t_4\Theta_4^4=(\eta_1\eta_2)^8$ and $\Theta_6^2=E_4$,
where $E_4^3=j\eta_1^{24}$ for the normalized Eisenstein series.
For $d=3$ we obtain
$(E_4/\Theta_3^2)^3=j t_3^2/h=a_3^3$.
For $d=4$ first raise to the sixth power to obtain
$(E_4/\Theta_4^2)^6=j^2t_4^3/H=a_4^6$.
The constant terms fix the roots. The logarithmic derivative of
$h$ is $(3E_2(3\tau)-E_2(\tau))/2=\Theta_3$, with
$E_2=24\partial\log\eta_1$.

For $d=4$ the vanishing order of $\Theta_4$ at the unique pole of
$t_4$ in the Fricke quotient is $1/4$, by the nonvanishing of the
eta product away from the cusps. Beukers' Theorem 1.13 applies.
The order for $d=3$ is exactly $1/3$ and his Corollary 6.2 gives
\eqref{e:beu} in this boundary case. For $d=6$ use his Lemma 6.3
and proof of Theorem 1.26. They give the square of
\eqref{e:beu}. The sum of the two square roots has constant
term two, a unit, so their difference vanishes modulo $p^3$.
\end{proof}

\section{The split primes}\label{sec:split}
The cubic specialization requires the first derivative as well as
the period value. We include the specialization argument because the
zero order $1/3$ is at the boundary of the ordinary criterion.

\begin{lemma}\label{lem:split}
For $p\equiv1\bmod3$, modulo $p^3$ one has
\[
 S_3\equiv S_6\equiv X-2p-Z,\qquad
 K_3\equiv(p-S_3)/5,\qquad K_6\equiv31(p-S_6)/506 .
\]
\end{lemma}
\begin{proof}
The sextic assertions are \cite[Theorem 1.17]{sy} and
\cite[Theorem 5.1]{prod}, after multiplication by $\chi$.
The prime factors of $506=2\cdot11\cdot23$ are all excluded by
splitting. We give the cubic argument using the polynomial in
\cite[Proposition 5.1 and proofs of Theorems 1.16 and 1.22]{beu}.

Put $\alpha=(1+\sqrt{-3})/2$ and $t=t_3$.
Beukers' Section 9.3 gives $t(\alpha)=t_0=-1/192$.
Since $j(\alpha)=0$, \eqref{e:jfun} selects $h(\alpha)=-1/243$
from the two solutions $-1/243,-1/3$.
Choose the sign of $y$ so that
$w=(x+3y\sqrt{-3})/2=c\alpha+d$ is a unit in the chosen embedding
in $\mathbb Q_p$, where $c=3y$, $d=(x-3y)/2$. This is possible
since $w\bar w=p$ and $x$ is a unit. Set $c'=-c$, $d'=d+c$,
so $c'\alpha+d'=\bar w$. The two integers are coprime because
the norm is prime. Choose integers $a,b$ with $ad'-bc'=1$.
Using $\alpha^2=\alpha-1$ gives
\[
 \gamma\alpha=\frac{a\alpha+b}{c'\alpha+d'}=\frac{\alpha+\ell}{p},
 \qquad \ell=ac'+b(c'+d').
\]
As $\gamma\in\Gamma_0(3)$, weight two gives
$\Theta_3(\gamma\alpha)=\bar w^2\Theta_3(\alpha)$.
Thus the branch
$Y=p^2\Theta_3(\tau)/\Theta_3((\tau+\ell)/p)$ has value $w^2$.

Write $T(Y,t)$ for the modular polynomial of the cited construction.
The coefficient assertions of Proposition 5.1(i)--(iii) give
\[
 T(Y,t)\equiv Y^p(A_0(t)+B_0(t)Y)\pmod{p^3},\qquad B_0\equiv1\bmod p.
\]
These assertions use the unique zero at the pole. The subsequent
degree estimate needed in truncation at order $1/3$ is supplied
by Corollary 6.2. The unit root at the cusp is
$\Theta_3(q)/\Theta_3(q^p)$, hence \eqref{e:beu} gives the polynomial
congruence $A_0+B_0 P_3\equiv0\bmod p^3$ since $t=q+O(q^2)$.
Evaluating the modular polynomial at $w^2,t_0$ proves
$P_3(t_0)\equiv w^2$. Also $T_Y(w^2,t_0)\equiv w^{2p}B_0(t_0)$
modulo $p^3$ is a unit. Implicit differentiation there gives
\[
 \frac{dY}{dt}(t_0)\equiv
 -\frac{A'_0(t_0)+B'_0(t_0)w^2}{B_0(t_0)}
 \equiv P'_3(t_0)\pmod{p^3}.
\]
The coordinate is regular since
$\partial\log t=(1-27h)\Theta_3/(1+27h)$ is nonzero there.

To compute this derivative, differentiate
$\Theta_3(\gamma\tau)=(c'\tau+d')^2\Theta_3(\tau)$ at $\alpha$.
With $f=d\log\Theta_3/d\tau$ this gives
$f(\gamma\alpha)=\bar w^2 f(\alpha)+2c'\bar w$ and
\[
 \frac{d\log Y}{d\tau}(\alpha)
 =(1-\bar w/w)f(\alpha)-2c'/w
 =(1-\bar w/w)\left(f(\alpha)+\frac2{\alpha-\bar\alpha}\right).
\]
Therefore $t_0Y'(t_0)=(w^2-p)\delta$, where
\[
 \delta=\frac{\partial\log\Theta_3-1/(2\pi\Im\alpha)}
               {\partial\log t}\bigg|_{\alpha}
 =-\frac13+\frac{E_2^*(\alpha)+3E_2^*(3\alpha)}
                 {12\partial\log t(\alpha)} .
\]
Here $E_2^*(\tau)=E_2(\tau)-3/(\pi\Im\tau)$ and the last equality
comes from $t\Theta_3^3=(\eta_1\eta_3)^6$. The weight-two
transformation of $E_2^*$, obtained by differentiating the eta
transformation formula, forces $E_2^*(\alpha)=0$ at the fixed point
of $\tau\mapsto1-1/\tau$. Hence $3E_2^*(3\alpha)=2\Theta_3(\alpha)$
and $\delta=-1/3+(1+27h)/(6(1-27h))=-1/5$ there.
This yields $K_3\equiv(p-w^2)/5$. Finally
$w^2=X-2p-p^2/w^2\equiv X-2p-Z\bmod p^3$ since $x=w+p/w$.
\end{proof}

\subsection{Evaluation of both split columns}
Set $S_*=X-2p-Z$ and $a=1/5,31/506$ for $d=3,6$ respectively.
Then $K_d\equiv a(p-S_*)$. Division of \eqref{e:prod} by the unit
$S_*$ gives
\[
 C_d^-\equiv (1+Aa^2)(S_*+p^2/S_*)-2Aa^2p
 \equiv(1+Aa^2)(X-4p)+2p \pmod{p^3}.
\]
For substitution in Lemma~\ref{lem:shift} the exact constants are
\[
 \begin{array}{c|ccccc}
 d&z&s&A&1+Aa^2&2zs\\\hline
 3&-9/16&2/9&25/2&3/2&-1/4\\
 6&-9/64000&5/36&506^2/5&966/5&-1/25600
 \end{array}
\]
In particular $X-4p=-27y^2$ recovers the sextic reciprocal evaluation
of \cite[Theorem 5.1]{prod}. For clarity, let a vector $(u,v,w)$
denote $uX+vp+wZ$. The substitutions are
\[
 \begin{aligned}
 \mathbf S&=(1,-2,-1),\qquad\mathbf K=a(-1,3,1),\\
 \mathbf C^-&=(1+Aa^2,-2-4Aa^2,0),\\
 \mathbf M&=(\mathbf C^- -2\mathbf S-\mathbf K/s)/(2A),\\
 \mathbf J&=\frac{z}{1-z}
      (3\mathbf M/2+(s+1/2)\mathbf K+s\mathbf S/2),\\
 \mathbf T&=2zs\mathbf C^-+2(z-1)\mathbf K-\mathbf S,\\
 \mathbf D&=(2+1/s)\mathbf C^-+2A\mathbf K-\mathbf S/s-(0,\epsilon_d,0)
      \pmod{p^2}.
 \end{aligned}
\]
For $d=3,6$ the numerators $2A\mathbf M$ are respectively
\[
 (2/5,-27/10,11/10),\qquad (242426,-971676,1972)/1265 .
\]
Indeed $2A/32388554=4/1265$ in the sextic case.
The first row for $\mathbf J$ uses $z/(1-z)=-9/25$.
Collecting coefficients gives the split entries in Theorems
\ref{thm:poly} and \ref{thm:recip}, with $C_d=C_d^--\epsilon_dp^2$.

\section{Cubic input at inert primes}\label{sec:input}
Suppose $p\equiv2\bmod3$, $p>5$. Sun's theorems
\cite[Theorems 2.8 and 5.8]{forms} give
\[
 K_3\equiv-p/5,\quad C_3^-\equiv2L+p,\quad
 T_3\equiv-L/2+3p/8\pmod{p^2}.
\]
From \eqref{e:t} we get
$S_3\equiv-(2L+p)/4+5p/8+L/2-3p/8=0$ modulo $p^2$.
Substitution into \eqref{e:m}, \eqref{e:j}, \eqref{e:d} gives
\[
 \begin{aligned}
 25M_3&\equiv 2L+p+9p/10,\\
 J_3&\equiv-9(3M_3/2-13p/90)/25,\\
 D_3&\equiv13(2L+p)/2-5p-p \pmod{p^2}.
 \end{aligned}
\]
These are the cubic inert entries, agreeing with
\cite[Theorems 3.7 and 4.7]{forms} after correcting for the cutoff.
At $p=5$, $B=3$, and direct summation gives
$(C_3,D_3,T_3)\equiv(3,2,18)\bmod25$, as required.

\section{Two coefficients of the Frobenius correction}\label{sec:transfer}
Continue to assume $p>5$ inert. Set $v=t_3/t_0-1$ with
$t_0=-1/192$. At the cusp let $\phi$ denote $q\mapsto q^p$.
We need the first correction to $v^\phi\equiv v^p\bmod p$
on the base, independently of the chosen branch.

\subsection{A simple pole on the base}
Let $U_0=1/t_0$ and $W=1/t_3=q^{-1}+O(1)$, a coordinate on
$X_0(3)^+$ with its only pole at the cusp. Consider the monic
polynomial $\Phi(W,Y)$ whose roots are $W(p\tau)$ and
$W((\tau+i)/p)$ for $0\le i<p$. We recall why
\[
 \Phi(W,Y)\in\mathbb Z[W,Y],\qquad
 \Phi(W,Y)\equiv(Y-W^p)(Y^p-W)\pmod p .
\]
Indeed each of the $p+1$ cyclic subgroups of order $p$ gives a
quotient carrying the image of the subgroup of order three. The
action of $\Gamma_0(3)$ permutes the quotients. The Fricke
involution also preserves this multiset of $W$-values, since
quotients by subgroups of coprime orders commute and $W$ is
Fricke invariant. The coefficients have no poles off the cusp and
are therefore polynomials in $W$. Their series are integral, as
the symmetric functions in the expansions at $q^p$ and
$\zeta_p^i q^{1/p}$ are invariant under cycling $q^{1/p}$ and
under cyclotomic Galois. Removing the leading term using a power
of $W$ proves integral polynomial coefficients by induction.
Reducing the $p$ fractional branches modulo $1-\zeta_p$ gives the
same root $W(q^{1/p})$ with multiplicity $p$, and the remaining
root reduces to $W^p$. Injectivity of the Laurent expansion
of $\Fp(W)$ proves the congruence.

Write $\Phi=(Y-W^p)(Y^p-W)+pR(W,Y)$. Substituting
$Y=W^\phi$ gives
\[
 \frac{W^\phi-W^p}{p}\equiv\frac{R(W,W^p)}{W-W^{p^2}}\pmod p .
\]
The denominator has simple zeros in characteristic $p$. Since
$v=f(W)=U_0/W-1$, it follows that
\[
 \begin{split}
 \mathcal D(v)&=\frac{v^\phi-v^p}{p}\bmod p\\
 &=\frac{f(W^p)-f(W)^p}{p}
   +f'(W^p)\frac{R(W,W^p)}{W-W^{p^2}}\bmod p
 =\frac{d_{-1}}v+d_0+O(v).
 \end{split}
\]
The first term is regular at $U_0$, a unit. Both $d_{-1},d_0$
belong to $\Fp$ and depend only on the base coordinate.

\subsection{Passage to a branch}
Take $i=4$ or $6$. On a branch through $t_3=t_0$, put $y_*=t_i$
and $A_*^2=\Theta_3^2/\Theta_i^2$, using the rational functions of
Lemma~\ref{lem:charts}. Thus $A_*^2=a_4/a_3$ or $1/a_3$.
Suppose $y_*(0)=1/b_i$ and $A_*(0)$ is a unit. Below we exhibit
integral series for both on the separated branches. Their coefficients
belong to the integers $\OO$ of a finite unramified extension of
$\mathbb Q_p$, with Frobenius $\sigma$. Set
\[
 r=(\log y_*)'(0),\quad u=(\log y_*)''(0),\quad
 b=(\log A_*)'(0),\quad \gamma=\epsilon_i A_*(0)/A_*^\sigma(0).
\]
Logarithmic derivatives mean $f'/f$ and its derivative in $v$.
Define $P=P_3(t_0(1+v))$, $Q=P_i(y_*)$, $R_2=[v^2]\overline P$,
where the bar denotes reduction modulo $p$. Put
\[
 Z_1=-d_{-1}R_2,\qquad Z_2=-d_0R_2,\qquad
 G=-1+\frac{108t_0}{2(1-108t_0)}=-\frac{59}{50}.
\]
In particular $Z_1,Z_2$ belong to $\Fp$.

\begin{lemma}\label{lem:transfer}
For either branch used below, if $r$ is a unit then
$S_i\equiv0\bmod p^2$ and $K_i\equiv0\bmod p$.
Writing $k_i=K_i/p\bmod p$ and $k_3=K_3/p\bmod p$, one has
\begin{align}
 k_3-\gamma r k_i&=b^\sigma Z_1,\label{e:first}\\
 \Omega_i=\frac{M_3-\gamma r^2M_i}{p}
 &\equiv k_3+\gamma u k_i+2\gamma b r k_i
      +2G(k_3-\gamma r k_i)+2b^\sigma Z_2\pmod p .\label{e:second}
\end{align}
The quotient on the left is integral in $\OO$.
\end{lemma}
\begin{proof}
First work in the rational function field generated by $h$ for
$i=6$ and by $h,H$ with \eqref{e:jfun} for $i=4$.
In the latter case the two rational maps to $j$ have degrees four
and three, also over $\Fp$. They are separable in both
characteristics. Their compositum has degree divisible by both
degrees and at most twelve, so the relation defines an irreducible
cover over either field. The extension over $v$ is separable since
$h\mapsto t_3$ has degree two.

At the cusp, \eqref{e:beu} gives
\[
 P^2(A_*^2)^\phi\equiv A_*^2 Q^2\pmod{p^2},
 \qquad P\equiv (A_*^2)^{(1-p)/2}Q\pmod p .
\]
For the second identity take the unit root $\Theta_3/\Theta_i$
at the cusp, whose reduction transforms by the $p$th power.
We explain the specialization of the first identity. The lift of
each generator $g$ over $v$ under $\phi$ is determined modulo $p^2$
by $g^\phi\equiv g^p\bmod p$ and $v^\phi=v^p+p\mathcal D(v)$.
Indeed for a separable defining equation $F(v,g)=0$ solve
\[
 g^\phi\equiv g^p-p
 \frac{F(v^p,g^p)/p+F_v(v^p,g^p)\mathcal D(v)}
     {F_g(v^p,g^p)}\pmod{p^2}.
\]
Use this first for $h$, then for $H$ using $h$ as the previous
generator. The denominators are nonzero in the residual function
field. In particular the expressions belong to the localization
with all such denominators inverted. Reduction embeds in the
Laurent series field at the cusp by irreducibility and the
nonconstant parameter. This proves the generic congruence by two
reductions, dividing by $p$ after the first. In the quartic case
one can see this division explicitly by using the basis
$1,H,H^2$ over the rational field in $h$, after clearing the
leading coefficient of the cubic relation.

Substitute the integral branch in $(\OO/p^2)((v))$.
Every denominator with nonzero reduction in the Laurent series
field has an inverse by lifting across the square-zero ideal $(p)$.
The branch map on the residual field is injective since $v$
is nonconstant and the cover is irreducible. By the same uniqueness
of the lifts, the denominator on the branch is the square of
\[
 A_*^\sigma(v^p)+p\mathcal D(v)(A_*^\sigma)'(v^p).
\]
This is Taylor expansion to first order in $p$, valid in the
Laurent ring because the single correction has at most a simple
pole. The sign of the square root is fixed by the second cusp
identity, since $A_*^\sigma(v^p)\equiv A_*(v)^p\bmod p$.
Indeed the sum of the two congruent factors is a unit in the
Laurent ring since $2\overline P$ is nonzero as a polynomial in
$v$. Consequently, if $Y=A_*(v)Q(v)/A_*^\sigma(0)$,
\[
\begin{aligned}
 P&\equiv Y-p b^\sigma\mathcal D(v)Y\pmod{p^2}
 &&\text{through degree two},\\
 P&\equiv Y\bmod p &&\text{through degree three}.
\end{aligned}
\]
The suppressed terms have order at least $p-1$ after any pole.

By Section~\ref{sec:input}, $\overline P$ has a zero of order at
least two. The second congruence gives the same vanishing for
$\overline Q$ and hence $K_i\equiv0\bmod p$ because $r$ is a unit.
In the first congruence the pole times $\overline Y$ contributes
no constant, so $S_i\equiv0\bmod p^2$.

For the third coefficient use $\theta=(1+v)d/dv$. The recurrence
in Lemma~\ref{lem:shift} implies
\[
 \theta^3\overline P=108t_0(1+v)
  (\theta+1/2)(\theta^2+\theta+2/9)\overline P .
\]
Only the coefficient of $(1+v)^p$ is affected by truncation and
its error is divisible by $p^3$. At zero the equation becomes
$6(1-108t_0)[v^3]\overline P+
 (6(1-108t_0)-3\cdot108t_0)R_2=0$.
Thus $[v^3]\overline Y=GR_2$.
Finally
\[
\begin{aligned}
 [v]P&=K_3,& 2[v^2]P&=M_3-K_3,\\
 {[v]}Y&\equiv\gamma rK_i,&
 2[v^2]Y&\equiv\gamma(r^2M_i+uK_i+2brK_i)\pmod{p^2}.
 \end{aligned}
\]
Comparing degrees one and two gives \eqref{e:first} and
\eqref{e:second}. In particular $\gamma r^2 M_i\equiv M_3\bmod p$
before division.
\end{proof}

\section{Conjugate tangents and the sextic specialization}\label{sec:finish}
\begin{lemma}\label{lem:tang}
At every inert prime $p>5$, $Z_1=1$ and $Z_2=49/100$ in $\Fp$.
If $a\in\Zp^\times$ is the unique cube root of $27/32$, then
\[
 M_4\equiv\frac{9L}{200a^2}+\frac{13p}{125}\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
On the sheet $h=-1/243$ choose $H=-1/256$, also over $j=0$.
Set $u_1=1+243h$ and $V=1+256H$.
The three relevant functions are
\[
 \frac{256V^3}{V-1}=\frac{27(u_1+8)u_1^3}{u_1-1},\qquad
 t_3=\frac{u_1-1}{3(u_1+8)^2},\qquad
 t_4=\frac{V-1}{16(V+3)^2}.
\]
In the first equation insert $V=u_1(c+d u_1+\cdots)$ and divide
by $u_1^3$. Comparison of the constant and linear terms gives
\[
 c^3=27/32,\qquad 3d/c+c=9/8,\qquad d=3c/8-c^2/3 .
\]
The derivative with respect to the slope at zero is $-768c^2$,
a unit, so each lift exists uniquely by the formal implicit
function theorem. The multiplier has
\[
 A_*^2=\frac{4V(u_1+8)}{9u_1(V+3)},\qquad
 A_*^2(0)=32c/27=c^{-2}.
\]
Writing $v=t_3/t_0-1$ gives
$v=-5u_1/4+19u_1^2/64+O(u_1^3)$.
Hence $u_1'=-4/5$, $u_1''=38/125$ at zero,
$V'=-4c/5$ and $V''=38c/125+32d/25$.
The resulting derivatives are
\[
 \begin{aligned}
 r&=-5V'/3=4c/3,&
 u&=-7(V')^2/9-5V''/3=(16c^2-98c)/75,\\
 b&=\tfrac12 u_1'(d/c+1/8-c/3)=(4c-3)/15 .
 \end{aligned}
\]

Cubing is bijective on $\Fp^\times$ and Hensel lifting gives $a$.
Let $\zeta$ be a primitive cube root of unity in the unramified
quadratic extension. Take $c=a\zeta$ and $A_*(0)=1/c$.
Then $c^\sigma=a\zeta^2$, $\gamma=\zeta$ and
$\gamma r^2=16a^2/9$ in $\Zp$. Equation \eqref{e:first} reads
\[
 -1/5-(4a/3)\zeta^2 k_4=((4a\zeta^2-3)/15)Z_1 .
\]
Independence of $1,\bar\zeta^2$ over $\Fp$ gives
$Z_1=1$, $k_4=-1/5$. For the next coefficient, putting these values
in \eqref{e:second} gives
\[
 \begin{aligned}
 \Omega_4&\equiv-1/5-\zeta(16c^2-98c)/375
      -8\zeta c(4c-3)/225\\
 &\quad -59(-1/5+4\zeta c/15)/25+2(4a\zeta^2-3)Z_2/15\\
 &\equiv 34/125-2Z_2/5-208a^2/1125
         +a(1+\zeta)(98/375-8Z_2/15)\pmod p .
 \end{aligned}
\]
Since the defining quotient $\Omega_4$ is in $\Zp$, its coefficient
of $\bar\zeta$ vanishes. This yields $Z_2=49/100$ and
$\Omega_4\equiv19/250-208a^2/1125$. Inserting the value of $M_3$
from Section~\ref{sec:input} proves the stated congruence.
\end{proof}

\subsection{The rational branch}
Over $h=-1/3$ the point has $t_6=1/b_6$. Here
\[
 y_*=\frac{h}{(1+27h)(1+243h)^3},\qquad
 A_*^2=\frac{1+27h}{1+243h},\qquad A_*^2(0)=1/10 .
\]
The value of $A_*^\sigma(0)$ is $\chi A_*(0)$, so $\gamma=1$.
For the derivatives write
$\mathcal E=h(1+27h)(1-27h)^{-1}d/dh$,
which is $(1+v)d/dv$. Thus
\[
 \begin{aligned}
 r&=\frac{1+27h}{1-27h}
 \left(1-\frac{27h}{1+27h}-\frac{729h}{1+243h}\right)\bigg|_{-1/3}
 =\frac{253}{100},\\
 u&=(\mathcal E^2-\mathcal E)\log y_*\big|_{-1/3}
 =-\frac{28711}{10000},\qquad
 b=b^\sigma=\frac12\mathcal E\log A_*^2\big|_{-1/3}=-\frac9{200}.
 \end{aligned}
\]
All these series are integral since $p>5$ and $dv/dh$ is a unit.
For $p\notin\{11,23\}$ the derivative $r$ is a unit as well.
Equations \eqref{e:first}--\eqref{e:second} and
Lemma~\ref{lem:tang} now give $S_6\equiv0\bmod p^2$ and
\[
 \begin{aligned}
 k_6&=(-1/5+9/200)\frac{100}{253}=-31/506,\\
 \Omega_6&\equiv-1/5+
 \left(-28711/10000-18\cdot253/20000\right)(-31/506)\\
      &\quad -\frac9{100}\left(-\frac{59}{50}+\frac{49}{100}\right)
      =\frac{131427}{2530000}\pmod p .
 \end{aligned}
\]
Solving for $M_6$ gives
\[
 M_6\equiv\frac{10000}{64009}
 \left(\frac{2L}{25}+
 \left(\frac{19}{250}-\frac{131427}{2530000}\right)p\right)
 =\frac{800L}{64009}+\frac{60853p}{16194277}\pmod{p^2}.
\]
This finishes Theorem~\ref{thm:poly}.
For the three remaining weights, \eqref{e:m}, \eqref{e:d} and
\eqref{e:t} give successively, modulo $p^2$,
\[
 \begin{aligned}
 C_6&\equiv 36K_6/5+2\cdot506^2M_6/5\equiv1280L+1922p/5,\\
 D_6&\equiv46 C_6/5+2\cdot506^2 K_6/5-\chi p
     \equiv11776L-(68448/25+\chi)p,\\
 T_6&\equiv-C_6/25600-64009K_6/32000
     \equiv-L/20+3441p/32000 .
 \end{aligned}
\]
For $p=11,23$ direct summation including the sign gives
\[
 \begin{array}{c|r|rrr}
 p&B&C_6\bmod p^2&D_6\bmod p^2&T_6\bmod p^2\\ \hline
 11&35&16&13&112\\
 23&6435&490&299&430
 \end{array}
\]
For instance one starts at $h_0=1$ and multiplies by
$24(2k+1)(6k+1)(6k+5)/((k+1)^3 b_6)$ at each step, keeping
the values modulo $p^4$ before division by the reciprocal
denominators. Substitution of $B$ in the table of
Theorem~\ref{thm:recip} gives these same residues, proving the theorem.

The cubic formulas of \cite[Conjecture 2.1]{early} are the reduction
modulo $p^2$ of the first three rows. Its Conjecture 2.2 follows
for $p>5$ since $-26082y^2/5+2p=(966X-3854p)/5$.
That version allows $p=5$ in its first sextic row. The base is a
nonunit there and the character vanishes. Even interpreting the
product over the rationals gives zero, whereas
$1280\cdot11\cdot9+1922\equiv17\bmod25$.
The journal formulation \cite{aims} excludes this prime.

\section{The exceptional prime and factorial normalizations}\label{sec:exception}
\begin{proof}[Proof of Corollary~\ref{thm:exception}]
The split assertion is Lemma~\ref{lem:split}.
For an inert prime we have $C_3^-\equiv2B^2\bmod p$,
$C_6^-\equiv1280B^2\bmod p$, both units.
For $d=3$ and for $d=6$ outside $11,23$, divide
\eqref{e:prod} by $p^2$ to obtain
\[
 \frac{S_3}{p^2}\equiv\frac{1+(25/2)/25}{2B^2}
 =\frac{3}{4B^2},\qquad
 \frac{S_6}{p^2}\equiv\frac{1+31^2/5}{1280B^2}
 =\frac{483}{3200 B^2}\pmod p .
\]
The same finite summation as in Section~\ref{sec:finish}
gives $(S_3,S_6)\equiv(605,363)\bmod 11^3$ at $11$ and
$(4761,0)\bmod23^3$ at $23$, as these formulas predict.
This proves $161S_3\equiv800 S_6\bmod p^3$. Since $161=7\cdot23$
and $7$ splits, the sole possible division problem is at $23$.
There $S_6\equiv-12\cdot23^3\bmod23^4$. For an integer certificate,
the two term recurrences have respective numerator factors
$6(2k+1)(3k+1)(3k+2)$ and $24(2k+1)(6k+1)(6k+5)$
over $b_d(k+1)^3$, for $0\le k\le21$. Start at
$\epsilon_d$ and sum through $k=22$ to get $150765,133837$
respectively modulo $23^4$. Consequently
\[
 (800/161)S_6\equiv-800\cdot12\cdot23^2/7
 \equiv1058\not\equiv4761\pmod{23^3}.
\]

For the second binomial form, let $q_0(z)$ represent $z\in\Fp$
in $\{1,\ldots,p\}$, and put
$G_0(z)=(-1)^{q_0(z)}(q_0(z)-1)!$ in $\Fp$. Wilson's theorem gives
$G_0(0)=1$ and $G_0(z)G_0(1-z)=(-1)^{q_0(z)}$ by pairing the
factorials. Also $G_0(z+1)=-z^*G_0(z)$, where $z^*=z$ for $z\ne0$
and $0^*=1$. These rules imply
\[
 G_0(z)G_0(z+1/2)=2^{1-q_0(2z)}G_0(1/2)G_0(2z).
\]
Indeed after dividing by $G_0(2z)$ the left side changes by a factor
$1/4$ under $z\mapsto z+1$ except at $0,-1/2$, where the factor is
$1/2$. The right side after division has these same ratios by
Fermat's theorem, and equality holds at zero.

Write $n=\lfloor p/3\rfloor$, $m=\lfloor p/12\rfloor$,
$N=2n+1=\lfloor2p/3\rfloor$. Then
\[
 \frac UB=\frac{n!(n+1)!}{m!(N-m)!}
 =\frac{G_0(n+1)G_0(n+2)}{G_0(m+1)G_0(N-m+1)} .
\]
Here $n+1=1/3$ in $\Fp$, and the two lower arguments are
$(7/12,13/12)$ or $(1/12,19/12)$ according as $c=1$ or $7$.
By the recurrence,
\[
 \frac UB=\frac4c\frac{G_0(1/3)^2}{G_0(1/12)G_0(7/12)} .
\]
Duplication at $1/12$ and $1/6$ gives the denominator as
\[2^{2-q_0(1/6)-q_0(1/3)}G_0(1/2)^2G_0(1/3)/G_0(2/3).\]
Since $q_0(1/6)=(p+1)/6$ and $q_0(1/3)=(p+1)/3$,
reflection and squaring yield $(U/B)^2=16\cdot2^{p-3}/c^2=4/c^2$.
This completes the proof.
\end{proof}

\section{Scope and reproducibility}
The conjugate-tangent calculation uses $p\equiv2\bmod3$
essentially, since the two slopes would be rational at split primes.
The comparison modulo $p^2$ gives no additional digit of $M_6$
at inert primes. At the first split prime $7$, $X=1$. For example
$S_3\equiv281$, $K_3\equiv151$ modulo $343$, so $S_3+5K_3\equiv7$.
Dividing the product identity yields $C_3^-\equiv145$
and subtracting $49$ gives $C_3\equiv96$.

The accompanying \texttt{verify.py} uses integer binomials and
exact rational cancellation. Running \texttt{python verify.py 401}
with Python 3.12.16 verified 1,067 congruences across 37 split
and 40 inert primes, including the quartic consequence of
Lemma~\ref{lem:tang}. These finite tests check arithmetic and
endpoints. The general argument is independent of the test range.

\subsection{Code and reproducibility}

The archive is available at Zenodo.
Reproducibility record: \href{https://doi.org/10.5281/zenodo.25738796}{10.5281/zenodo.25738796}.
The principal scripts in directory \texttt{03\_tangent\_periods} are \texttt{verify.py} and \texttt{algebra.py}.
The archive also includes the recorded outputs and SHA-256 manifest.
For the common GPU residue comparison, see \texttt{gpu/vector.cu},
\texttt{gpu/run.py} and \texttt{gpu/verify.py}. The latter independently
reproduces the CUDA result using exact binomial arithmetic. The recorded
table contains 3,088 rows over 193 primes, with 23,539 unpadded residues.
This computation provides finite consistency checks.

\section{Provenance statement}
This manuscript was developed from earlier research drafts with
substantial assistance from OpenAI's ChatGPT and Codex in mathematical
derivations, literature searches, exposition, programming and review.
Independent human verification of this version is pending, especially
for the passage from the modular quotient to separated local branches.
No formal verification is claimed.

\end{document}